\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,enumitem,tabularx}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{153452}
\definecolor{accent}{HTML}{006C68}
\definecolor{warn}{HTML}{9B2D20}
\usepackage[colorlinks=true,allcolors=accent,pdftitle={The complexity of choice: an overview},pdfauthor={Sebastian Ben Daniel}]{hyperref}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{problem}{Open problem}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}

\newcommand{\PH}{\mathsf{PH}}
\newcommand{\UP}{\mathsf{UP}}
\newcommand{\coUP}{\mathsf{coUP}}
\newcommand{\pp}{\mathsf{P/poly}}
\newcommand{\npp}{\mathsf{NP/poly}}
\newcommand{\NPMV}{\mathsf{NPMV}}
\newcommand{\NPSV}{\mathsf{NPSV}}
\newcommand{\FP}{\mathsf{FP}}
\newcommand{\FSP}{\mathsf{FS}_2\mathsf{P}}
\newcommand{\SP}{\mathsf{S}_2\mathsf{P}}
\newcommand{\Ecls}{\mathsf{E}}
\newcommand{\Avoid}{\textsc{Avoid}}
\newcommand{\Gen}{\mathcal G}
\newcommand{\GenTwo}{\mathcal G_2}
\newcommand{\OWF}{\mathsf{OWF}}
\newcommand{\High}{\mathsf{High}}
\newcommand{\preN}{\preceq_{\mathrm{NP}}}

\newcommand{\negl}{\mathrm{negl}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bits}{\{0,1\}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\ee}{\mathrm e}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\paperref}[1]{Paper~#1~\cite{p#1}}
\newcommand{\frontmatter}[2]{\thispagestyle{plain}
{\small\sffamily\bfseries\color{accent}COMPLEXITY OF CHOICE\quad / \quad #1\quad / \quad 1 JANUARY 2027}\par
\vspace{12pt}
{\fontsize{20}{24}\selectfont\bfseries\color{ink}#2\par}
\vspace{9pt}}

\begin{document}

\frontmatter{OVERVIEW}{The complexity of choice:\\ an overview}
{\large\color{ink}What it costs to keep one answer when several are valid\par}
\medskip
{\color{ink}Sebastian Ben Daniel\par}{\small\color{ink}Ben-Gurion University of the Negev\quad\texttt{sebastia@post.bgu.ac.il}\par}

\begin{abstract}
A nondeterministic computation finds an answer by guessing it and checking it. When several answers are valid it finds all of them, and keeping exactly one is a separate task. This overview presents a series of twenty-two papers that measure the cost of that task. The series asks the question at three levels. In the worst case, refining a multivalued $\NP$ function to fewer outputs, or coupling two $\NP$ decisions, is governed by the hypothesis $\coNP\not\subseteq\npp$, and the guarantees available relative to every oracle are given by exact values of finite games: mixtures of monotone maps versus stochastically ordered systems of output laws. On samplable inputs, the same choice problems characterize one-way functions when the chooser is randomized, and one-sided pseudorandom generators against nondeterministic circuits when the chooser is nondeterministic. One fixed two-slot experiment exhibits both characterizations with the same sharp threshold $2/3$. At the level of single functions, the series studies singleton fibers: certificates that a preimage is unique, the threshold $K^t(x)>|x|-2$ for time-bounded Kolmogorov complexity, and how much injectivity can be extracted from an arbitrary one-way function by fixed linear maps. Oracle constructions mark where each method stops. Combinatorial results on binary linear hashing and an information-theoretic bound for broadcast proofs with side information supply the constants. We state the main results, show how the papers depend on one another, and list the open problems that would most change the picture.
\end{abstract}

\tableofcontents

\section{The question}
\label{sec:question}

\topic{Finding versus choosing.}
An $\NP$ machine with an output tape defines a multivalued function: on input $x$ its value is the set of strings written on accepting paths. Finding \emph{some} valid answer is the usual notion of $\NP$ search. Choosing means more. The computation must commit to one answer, so that every accepting path agrees on it. Hemaspaandra, Naik, Ogihara and Selman \cite{hnos} showed that if every $\NP$ function with at most two outputs could be refined to a single-valued one, the polynomial hierarchy would collapse. Valiant and Vazirani \cite{vv} showed that a random hash isolates a unique witness with inverse-polynomial probability. Between these two classical facts lies a large territory. How many outputs can be discarded? With what probability can one be kept? Does the answer change when the instance is drawn from an efficient sampler, when the chooser has private randomness, or when the chooser may consult further $\NP$ proofs?

The series \emph{Complexity of Choice} \cite{p1,p2,p3,p4,p5,p6,p7,p8,p9,p10,p11,p12,p13,p14,p15,p16,p17,p18,p19,p20,p21,p22} answers these questions in a uniform language. The aim of this overview is to present that language, the results it produces, and the problems that remain. We do not repeat proofs. Each section points to the paper where a statement is proved, and Section~\ref{sec:guide} gives a reading guide.

\topic{Three rows.}
The results fall into rows according to the assumption that makes choice hard.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Worst case.} The hypotheses $\NP\not\subseteq\pp$ and $\coNP\not\subseteq\npp$ govern choice on worst-case instances. An adversary that may choose any distribution on circuits defeats every chooser above an explicit threshold.
\item \emph{Ordinary cryptography.} When the instances must come from an efficient sampler and the chooser is a randomized algorithm, the threshold is attained exactly when one-way functions exist.
\item \emph{Nondeterministic cryptography.} When the instances are sampled and the chooser is a nondeterministic circuit, which can verify every valid answer, the relevant hypothesis is $\Gen$: the existence of a one-bit-stretch generator whose outputs no small nondeterministic test accepts noticeably less often than uniform strings. These are Rudich's super-bits at polynomial security \cite{rud}.
\end{itemize}
The rows are linked by simple implications. $\Gen$ implies ordinary pseudorandom generators against circuits and hence one-way functions. It also implies $\coNP\not\subseteq\npp$, which implies $\NP\not\subseteq\pp$. The series proves that neither of the first two implications can be reversed by relativizing methods (Section~\ref{sec:map}). The main point of the series is that the \emph{same} choice problems, often with the \emph{same} constants, characterize each row.

\topic{A guiding example.}
Fix a public map $J$ from $n$ to $2n$ bits. Choose the left slot, the right slot, or both, each with probability $1/3$. Fill each chosen slot with $J$ of an independent uniform seed and each other slot with a uniform string. The task is to retain exactly one slot that contains an image. Always taking the left slot succeeds with probability $2/3$. \paperref{7} constructs one fixed polynomial-time $J$ for which:
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.33\linewidth}>{\raggedright\arraybackslash}p{.60\linewidth}@{}}
\toprule
Hypothesis & Success is at most $2/3+\negl(n)$ for\\
\midrule
One-way functions exist & uniform randomized algorithms that choose a slot\\[2pt]
$\Gen$ holds & polynomial-size nondeterministic procedures that retain a set of certified slots and win only on a singleton\\
\bottomrule
\end{tabular}
\end{center}
Each row is an equivalence. The constant $2/3$ is the value $2/(t+2)$ at $t=1$ pair, and the same constant governs the worst-case block laws of \paperref{3} and the planted samplers of \paperref{4}. This coincidence is not an accident. In each setting the proof replaces one planted alternative by two, one pair at a time, and charges each replacement to a one-sided comparison.

\topic{Earlier work.}
The series grew out of two earlier reports. The first shows that constant-probability witness isolation implies $\NP\subseteq\pp$ \cite{bdconst}. The second studies obfuscation and the limits of witness isolation \cite{bdobf}. The one-sided comparison lemma of \cite{bdconst} is the starting point of \paperref{1}. The isolation line has continued outside the series: inverse-polylogarithmic success at witness isolation already implies $\NP\subseteq\pp$ \cite{bdpolylog}, success $n^{-1+\eta}$ for a fixed $\eta>0$ implies $\coNP\subseteq\npp$ \cite{bdpoly}, and isolation on average over samplable ensembles is studied in \cite{bdavg1,bdavg2}.

\topic{Status.}
Three papers of the series are posted on the Hexagon preprint server: \paperref{7}, \paperref{12} and \paperref{20}. The other nineteen are working papers that are not yet posted; we cite them by title and number. Several contain oracle constructions with long combinatorial arguments, and these have not yet been checked independently. We flag them in Section~\ref{sec:map}. Statements of priority are provisional.

\section{The vocabulary of the series}
\label{sec:vocab}

\topic{Refinement.}
Write $\NPMV$ for multivalued $\NP$ functions and $\NPSV$ for those with at most one output. A \emph{refinement} $g$ of $f$ satisfies $g(x)\subseteq f(x)$ and $g(x)\ne\emptyset$ whenever $f(x)\ne\emptyset$. Refining to at most $q$ outputs is the worst-case form of choice studied in \paperref{1} and \paperref{2}.

\topic{One-sided comparison.}
For distributions $X,Y$ write $X\preN Y$ if every polynomial-size nondeterministic circuit $T$ satisfies $\Pr[T(X)=1]\le\Pr[T(Y)=1]+\negl$. The comparison has a direction. A nondeterministic test that favors $Y$ cannot be complemented into one that favors $X$. This asymmetry is the source of most results in the series.

The basic worst-case fact is a minimax lemma of \paperref{1}, going back to \cite{bdconst}. Unless $\coNP\subseteq\npp$, for each size bound and each inverse polynomial $\epsilon$ there are distributions $\mu_0$ on unsatisfiable circuits and $\mu_1$ on satisfiable circuits with $\E_{\mu_0}T\le\E_{\mu_1}T+\epsilon$ for every small nondeterministic $T$. In words, no small nondeterministic test can reliably prefer unsatisfiable instances.

\begin{definition}[One-sided generation]
$\Gen$ is the hypothesis that some uniform polynomial-time $G_n:\bits^n\to\bits^{n+1}$ satisfies $U_{n+1}\preN G_n(U_n)$.
\end{definition}
Under $\Gen$ the complement of $\im G_n$ is a $\coNP$ set of density at least $1/2$ that no $\npp$ circuit decides, so $\Gen$ implies $\coNP\not\subseteq\npp$. Recall that $\coNP\subseteq\npp$ would collapse $\PH$ to its third level by Yap's theorem \cite{yap}.

\topic{The incompressibility threshold.}
Let $K^t(x)$ be the length of the shortest program that prints $x$ within $t(|x|)$ steps. The predicate
\[
\High^t_N(x)=\ind\{K^t(x)>N-2\},\qquad |x|=N,
\]
holds for at least three quarters of all strings and is in $\coNP$. Liu and Pass \cite{lp} related one-way functions to the average-case hardness of $K^t$. \paperref{8} shows that mild hardness of $\High^t$ for randomized algorithms is equivalent to one-way functions, and mild hardness for nondeterministic circuits is equivalent to $\Gen$. The second row is the new one.

\topic{Singleton fibers.}
For a map $f$, an input $x$ is a \emph{singleton} if it is the only preimage of $f(x)$. The \emph{hard-singleton density} of $f$ is the mass of singletons on which every efficient inverter fails. It measures how much injectivity can be extracted from $f$. By \paperref{11}, constant hard-singleton density against $\pp$ is equivalent to constant-error hardness of $\High^t$ for circuits.

\topic{Two values of a choice game.}
Many results are phrased through finite games. A computation sees several circuits and reports a set of labels, each justified by an $\NP$ certificate. The score depends on the set $S$ of satisfiable circuits and on the reported labels. With fixed coins an $\NP$ procedure is \emph{monotone}: making more circuits satisfiable can only add certified labels. A randomized procedure is therefore a mixture of monotone maps, and the best such mixture is the \emph{realizably monotone value}. A weaker requirement asks only that the output laws $(\mu_S)$ be stochastically ordered in $S$. The best such system is the \emph{stochastically ordered value}. Fill and Machida \cite{fm} studied when the two notions of monotonicity coincide. \paperref{2} shows that the first value is exactly what can be guaranteed relative to every oracle, and the second is exactly what is compatible, relative to some oracle, with $\coNP\not\subseteq\npp$.

\section{Worst-case choice}
\label{sec:worst}

\topic{How many outputs can be discarded? (\paperref{1})}
Suppose every $\NPMV$ function can be refined to at most $2^{m^{1-\epsilon}}$ outputs on inputs of length $m$. Then $\coNP\subseteq\npp$, even if the refining machines receive polynomial advice. A single function suffices: its outputs are sets of positions that could contain all unsatisfiable instances in a tuple. The proof plays the one-sided comparison against $\binom{k}{\lfloor k/2\rfloor}$ candidate output sets and forces almost that many distinct outputs on some fully satisfiable tuple. Ogihara's theorem \cite{ogi} gives $\PH=\Sigma_2^p$ from polynomial bounds $m^{\alpha}$, $\alpha<1$. \paperref{1} supplies matching oracles: refinement to $m/2^{\sqrt{\log m}}$ outputs is compatible with $\PH\ne\Sigma_2^p$, and refinement to $2^{\lfloor m/2^{\sqrt{\log m}}\rfloor}$ outputs is compatible with an infinite hierarchy. For randomized refinements with success $m^{-\gamma}$ and output bound $2^{m^{\beta}}$, the advice implication holds relative to every oracle exactly when $\beta+\gamma<1$.

For fixed finite sets of multiplicities, Hemaspaandra, Ogihara and Wechsung \cite{how} gave a sufficient numerical criterion (the narrowing-gap condition) and conjectured a second-level collapse in all other cases. \paperref{1} classifies the consequences relative to every oracle. When the gap condition fails, every $\coNP$ language has quadratic advice. When it fails on one or two sizes, $\PH=\Sigma_2^p$. When all pairs are feasible, an oracle sits above the second level, so the full conjecture needs a nonrelativizing argument. The example $\{3,5,7\}\to\{1,4,5\}$ separates the two tests.

\topic{When can two $\NP$ decisions be coupled? (\paperref{2})}
Take an $\NP$ function with one or two outputs on every input, and ask a randomized $\NP$ procedure to keep exactly one. Relative to every oracle the best guarantee is $(\sqrt5-1)/2\approx0.618$. Relative to some oracle in which $\coNP\not\subseteq\npp$, every guarantee below $2/3$ is achievable. Beating $2/3$ by an inverse polynomial implies $\coNP\subseteq\npp$ in every world. \paperref{2} shows that this gap is an instance of the two values of Section~\ref{sec:vocab}, for every finite choice game.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item The realizably monotone value is exactly the relativizing guarantee. The stochastically ordered value is exactly the guarantee compatible with $\coNP\not\subseteq\npp$ relative to some oracle. One oracle realizes all rational stochastically ordered systems at once while a $\coNP$ language needs nondeterministic circuits of size $2^{\Omega(n/\log n)}$.
\item The two values agree when the patterns form a tree. On two input bits they can be $2/5$ and $1/2$.
\item The same gap is the relativizing boundary for embeddings of $\NP$ partitions in the sense of Kosub \cite{kosub}. Stochastic monotonicity is necessary under $\coNP\not\subseteq\npp$, and relative to oracles it is sufficient even when the Boolean hierarchy is strict. So a four-colored diamond embeds into a distributive lattice that admits no color-preserving homomorphism from it.
\item For single-valued refinement of two or three outputs, the universal value lies in $[0.643,0.68]$, against $3/4$ for the stochastic relaxation.
\end{itemize}

\topic{Which witnesses can be checked together? (\paperref{3})}
Given $k$ pairs of circuits with at least one satisfiable circuit per pair, keep exactly one side of every pair at once. When each circuit has at most one witness this is witness isolation on $k$ tagged instances. A general transfer theorem turns finite games on hidden alternatives into nonuniform collapses, and the threshold depends on how witnesses are verified.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Block Law.} If verification is split into deterministic blocks of size $O(\log n)$ without cross-block witnesses, the exact threshold under $\NP\not\subseteq\pp$ is $\prod_{B}2/(|B|+2)$, in particular $(2/3)^k$ for separate pairs.
\item \emph{Joint verification.} With one full tuple, or even arbitrary extra $\NP$ proofs, the threshold rises to $2/(k+2)$ under $\coNP\not\subseteq\npp$. At $k=\lceil\log^2 n\rceil$ separate verification collapses $\NP$ into $\pp$ at any inverse-polynomial rate, while joint verification attains $\Theta(1/\log^2 n)$.
\item \emph{$q$-ary alternatives.} With $q$ sides per position the threshold is $(1+k(1-1/q))^{-1}$, attained for prime powers $q\ge k$ by Vandermonde parity checks.
\item \emph{Hybrid Block Law.} When all blocks but one have deterministic verifiers and the last may use arbitrary $\NP$ proofs, every monotone event obeys the product law with blocks capped at size $C\log n$. With $m$ large blocks the success drops to $o(1/(b(\log n)^{m-1}))$.
\end{itemize}

\topic{Choice from a pair versus a crowd (\paperref{17}).}
Chen, Hirahara and Ren \cite{chr} and Li \cite{li} solve range avoidance by a single-valued $\FSP$ algorithm. By Korten's theorem \cite{korten}, a single-valued $\FP^{\NP}$ algorithm would give near-maximum circuit lower bounds for $\Ecls^{\NP}$. An $\SP$ referee only decides between two candidates, so the gap is a question about choice: is single-valued choice from a pair as strong as unaided choice? \paperref{17} maps where the notions separate. It characterizes second-level one-sided generation $\GenTwo$ by worst-case pair selection, locates a discard threshold for avoidance (narrowing to half the space takes one $\NP$ query, while narrowing to $\lfloor n/(40\log n)\rfloor$ seed bits gives an advised near-maximum lower bound for $\Ecls^{\NP}$), and extends Wilson's oracle \cite{wilson} so that $\Avoid$ lies in $\FSP$ but not in $\FP^{\NP}$, even with $S^{1/8}$ bits of advice. It also notes that polynomially secure $\Gen$ gives an $\npp$-natural-proofs barrier for lower bounds of size $N^{\theta}$ by Rudich's argument \cite{rud}.

\section{Choice on samplable inputs}
\label{sec:sampled}

\topic{Planted witnesses and one-way functions (\paperref{4}).}
The worst-case thresholds use distributions that need not be samplable. \paperref{4} asks for the uniform counterpart. A sampler outputs a batch of blocks of circuit pairs with a private witness tuple per block, and a block filter wins a block when exactly one feasible side-word survives. For every fixed block size $b$, one-way functions exist if and only if some sampler defeats every efficient filter on the whole batch. The proof starts from an arbitrary one-way function and proves sharp concentration: no filter wins even a $(2/(b+2)+n^{-1/2+\eta})$-fraction of good blocks except with negligible probability. From injective or regular one-way functions the exact planted Block Law holds for $O(\log n)$-size blocks.

\topic{Sampled games and the two values (\paperref{5}).}
When inputs of a finite choice game come from efficient samplers, beating the realizably monotone value by an inverse polynomial is equivalent to one-way functions under randomized comparisons, and to one-bit-stretch generators with one-sided security against nondeterministic circuits under $\NP$ comparisons. On a four-state game, raising the guaranteed score from $40\%$ to $41\%$ realizes both equivalences. Sampling is essential: an oracle lets the game attain its full stochastic value $1/2$ on every pair of circuits, keeps $\coNP$ exponentially hard on explicit distributions, and makes every polynomial-time function distributionally invertible. In the same oracle a total $\NP$ relation has at most two witnesses, almost always one, yet no globally single-valued $\NP$ transducer finds even its first bit with probability noticeably above $1/2$. Hard choices therefore exist without one-way functions, relative to an oracle.

\topic{Demi-bits without super-bits (\paperref{6}).}
Rudich distinguished super-bits, which must give every dense set accepted by a small nondeterministic test at least its uniform probability up to a small loss, from demi-bits, which must only hit every such set \cite{rud}. Super-bits at polynomial security are exactly $\Gen$. Rudich asked whether demi-bits imply super-bits \cite[Open Problem~1]{rud}, and Tzameret and Zhang \cite{tz} describe the question. \paperref{6} builds an oracle with an injective generator that is both a cryptographic pseudorandom generator and an exponentially hard demi-bit, while no super-bit exists. The same oracle has an exponentially secure one-way permutation and an infinite polynomial hierarchy. All four combinations of existence of one-way functions and of demi-bits are realized while every one-sided $\NP$ comparison of samplable distributions forces negligible statistical distance. The mechanism is a sparse set of exceptional seeds. In particular no relativizing argument derives $\Gen$ from one-way functions.

\topic{One-sided comparison and witness isolation (\paperref{7}).}
\paperref{7} is the hub of the series. Its first main theorem gives three equivalent forms of $\Gen$, each with persistent inverse-polynomial loss against all small $\NP$ procedures:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item some samplable $X,Y$ admit only $\NP$ tests with advantage at most $d(X,Y)-\delta$ in the direction $X$ minus $Y$;
\item some efficient map makes single-preimage selection on a random seed's image fail with probability at least $\delta$;
\item some uniform length-preserving map makes tests of range nonmembership err with probability at least $\delta$ on uniform inputs.
\end{enumerate}
The key step amplifies any inverse-polynomial shortfall from the optimal one-sided advantage into a generator. A minimax argument restricts the two halves of $X-Y$ to submeasures that small $\NP$ tests cannot separate, and a hashing estimate of log preimage counts converts the resulting entropy gain into stretch, without sampling the minimax law. In the converse direction, if $\Gen$ fails, a near-optimal test selects the correct next bit of a hidden word along the posterior path.

The sharp form of item~2 is the two-slot table of Section~\ref{sec:question}, and the threshold for $t$ pairs is $2/(t+2)$. Further consequences are an upper bound $O(R^{-1+\varepsilon})$ for isolating full preimages and planted sparse bounded-occurrence 3-CNFs, and, under $\Gen$, a language in $\coNP/O(\log n)$ on which small nondeterministic circuits err with probability $1/2-n^{-1/16}$, by monotone amplification.

The second main theorem is an oracle barrier for constant error. Under $\Gen$, \paperref{7} gives one map whose range nonmembership has uniform error at least $N^{-\eta}$ for every fixed $\eta>0$. For every advice allowance $a(N)=o(\log N)$ there is an oracle with a secure generator from $m$ to $3m$ bits, one factor-two band of whose output probabilities carries mass at least $1/100$ at every large length, yet every polynomial-time length-preserving map with $a(N)$ advice bits admits $\NP$ tests with vanishing error along a subsequence. With $O(\log N)$ advice bits, which identify the band, constant hardness persists. A second oracle, built on a multi-scale lattice, keeps a stretched-exponentially secure generator while every map of a natural single-call form has error $O(\Delta/k)$. A universal complete map reduces the constant-error question to a single map.

\topic{Lossy compression and certified counting (\paperref{22}).}
If $G$ stretches $n$ bits to $n+c$ bits with one-sided security, every small encoder of its output into $n+a$ bits, $a<c$, loses at least as much information about the seed as if the range were a random set of density $2^{-c}$. List-decoding success, image size, Shannon and R\'enyi entropy and the largest load all obey their binomial benchmarks. For $a=0$ and growing stretch the single-guess bound tends to $1-1/\ee$. Ordinary pseudorandomness does not give these bounds. \paperref{22} also answers, in the circuit model, the prefix question of Tzameret and Zhang \cite{tz}, and shows that failure of $\Gen$ is equivalent to certified estimation, with a unique output, of preimage counts and of conditional statistical distance.

\section{Certificates of uniqueness and incompressibility}
\label{sec:certificates}

\topic{Singleton certificates (\paperref{8}).}
Suppose a public map supplies one preimage of every output. Can a short certificate establish that it is the only one? For a fixed map this is a decision problem on uniform strings, and \paperref{8} identifies it with the threshold $\High^t$. The predicate $K^t(x)>|x|-2$ is mildly hard for randomized algorithms exactly when one-way functions exist, and mildly hard for nondeterministic circuits exactly when $\Gen$ holds. In the hard case a counting bound holds inside every dense accepting set, at every computable threshold between $N^{\varepsilon}$ and $N-2$. In the other direction, when $\Gen$ fails, small $\coNP$ sets with advice approximate sampler ranges. This gives the exact value of $K^t$ with a unique nondeterministic output on almost all strings, and a unique nondeterministic estimate of the surprisal $-\log\Pr[L(U_s)=y]$ within $4$ bits for every sampler. Such estimates characterize the failure of $\Gen$. The ordinary row is close to results of Liu and Pass \cite{lp}, Impagliazzo and Levin \cite{il90} and Goldberg, Kabanets, Lu and Oliveira \cite{gklo}. The nondeterministic row is new.

\topic{Agreeing on witnesses (\paperref{9}).}
Given a list of strings, find many with short programs. \paperref{9} constructs a public list of translations for which this search problem is total. Under one-wayness, printing a solution is hard. Under $\Gen$, even agreeing on the indices is hard. Both implications have converses. For $m$ independent public-preimage questions, a sharp binomial bound governs the probability that all certified outputs are correct, and for time-bounded incompressibility on uniform strings this probability is $m^{-1/2+o(1)}$. When one common proof is broadcast to receivers with side information, simultaneous success is bounded by the zero-error index coding rate of the side-information graph. With private $\NP$ witnesses the bound changes: monotone strategies gain from side information only on graphs with a directed even cycle, and on the directed triangle the single-slot value $3/16$ lies strictly between the monotone value $1/8$ and the index-coding value $1/4$.

\topic{Short proofs of incompressibility (\paperref{10}).}
Can a small circuit certify, with $o(N)$ proof bits, that a uniform string has no short fast description? \paperref{10} gives a conditional linear lower bound for unrestricted verifiers, from deterministic inversion hardness at exponential circuit size, and an equivalence at that scale. An oracle places the witness threshold at any slowly varying budget between superlogarithmic and half-linear. The same oracle gives sharp thresholds for recognizing singleton fibers and can collapse $\PH$ to $\UP\cap\coUP$ while defeating nonuniform one-sided generators. Unconditional lower bounds cover conjunctions of local checks, unate functions, constant-depth circuits, Boolean combinations of halfspaces and verifiers with limited communication. Removing a multiplicity condition in the communication bound would give a new Arthur--Merlin communication lower bound.

\topic{Hardness on singleton fibers (\paperref{11}).}
For uniform inputs and circuits, constant-error hardness of $\High^t$ is equivalent to inversion hardness on a constant-density set of singleton inputs, with density preserved up to a constant factor. A sufficient condition uses one estimate of the maximum log preimage count in a batch. An oracle with a one-way function makes every uniform transformation that discloses its forward answers, even in a short list, invertible on almost all of its singleton inputs along a subsequence. This is the first of a sequence of barriers continued in Papers 13, 14, 16, 18 and 19.

\topic{Does $\coNP\not\subseteq\npp$ imply $\Gen$? (\paperref{15}).}
A positive answer would place every $\Gen$-conditional result of the series on a classical worst-case assumption. \paperref{15} gives two answers. Relativizing techniques cannot prove it: an oracle keeps a $\coNP$ language hard for nondeterministic circuits of size $2^{n/40}$, keeps the worst-case gap problem for $K^t$ with thresholds $n/4+O(\log n)$ and $3n/4$ equally hard, and keeps a one-way permutation secure against circuits of size $2^{m/4}$, yet every uniform generator is broken by a uniform $\UP$ test. In the other direction, restricting instances to logarithmic computational depth gives an unconditional characterization: $\Gen$ holds if and only if a depth-restricted promise version of the $K^t$ threshold problem, which lies in $\coNP$, is not in i.o.-$\npp$. The hard instances of low $K^t$ in the oracle fall outside this depth promise by a linear margin: each of them can be recovered from $n/8+O(\log n)$ bits by exhaustive search. A proof of the converse would therefore have to reduce hardness on instances outside the promise to hardness on instances of logarithmic depth, by non-relativizing means.

\section{Extracting injectivity from one-way functions}
\label{sec:isolation}

By Section~\ref{sec:certificates}, constant-error hardness of $\High^t$ against circuits is the same as constant hard-singleton density. How much density can be extracted from an \emph{arbitrary} one-way function $f$ on $m$ bits? The natural constructions apply $f$ to $q$ private inputs $X=(x_1,\ldots,x_q)$ and publish a fixed function of $X$ and the replies $f^q(X)$. The systematic linear maps $X+Tf^q(X)$, for a fixed binary block matrix $T$, are the main test case.

\topic{Positive results.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \paperref{18}: an explicit matrix $T$ with $q=O(m^2)$ blocks, independent of $f$, makes every polynomial-size inverter miss singleton mass $\omega(\log m/m)$, for every length-preserving one-way function, even one without singleton inputs. With security $2^{-s}$ the density is $\Omega(s/m)$, which is constant under exponential security. Only one block row needs rank greater than one.
\item \paperref{16}: one fixed uniform matrix with $O(m^2)$ blocks preserves the one-wayness of every permutation; outside an exponentially small set the map is a bijection. With $O(m^3)$ blocks, efficient reversible coordinate changes represent any length-preserving function together with its fiber sizes.
\item \paperref{21}: for every $d=O(\log m)$ one uniform matrix of ordered width $m-d$ makes every inverter fail on singleton mass at least $1/\ee-o(1)$, for every one-way permutation. As $d\to\infty$ the fiber size at a random seed converges to $1+\Pois(1)$. The constant comes from the Poisson law of \paperref{20}.
\end{itemize}

\topic{Oracle limitations.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \paperref{13}: one oracle keeps a one-way function secure against circuits with access to the whole oracle, while every relativizing transformation whose fresh calls follow few chains is easy on its singleton inputs. Each chain may be long and hide every answer. The same oracle handles coarse lists of answers, residual records of bounded VC dimension, fixed linear sketches of up to $m$ inputs, and public universal hashing of $o(m^2/\log^2N)$ inputs.
\item \paperref{14}: for maps revealing a sketch of the seed and a function of $q$ hidden forward replies, a polynomial-size inverter misses vanishing singleton mass for every regular sketch when $q=o(m^2/\log^2N)$, and for arbitrary sketches when $q\le m^{1+o(1)}$. The proof uses families of possible query sets, called menus. A second part lets the final computation read the private seed, and a family built from Gabidulin codes marks where those criteria stop.
\item \paperref{16}: one oracle makes four classes of matrices invertible on singleton seeds, among them ordered width $m-\omega(\log m)$. A separate oracle allows list inversion of general linear maps under a block-distance condition, including every maximum rank distance kernel at $q=2m$.
\item \paperref{18}: with one unrestricted row and all other block rows of rank at most $(1-\delta)m$, a regular oracle one-way function admits inversion up to joint error $O(s/m)$, matching the positive result. Relative to one oracle, constant hardness fails for every family with $o(m/\log m)$ rows of high rank. A universal relativizing construction must have its $j$th largest row rank at least $m-O(j\log m)$.
\item \paperref{21}: when $d$ is not $O(\log m)$, an oracle supports a one-way permutation for which every polynomial-block family of width at most $m-d$ is invertible with vanishing error. Together with the positive result this makes $m-O(\log m)$ the exact ordered-width threshold.
\end{itemize}

\topic{The isolation threshold (\paperref{19}).}
\paperref{19} asks what fully black-box constructions can guarantee. Let $P^f$ make $Q$ adaptive queries, and let a reduction make $q_f$ forward queries and $k$ inverter calls. A lexicographically first capped table bounds the guaranteed density by $O((\min\{k,r\log(ek/r)\}+\log(Qq_fkm/\varepsilon_R))/m)$, where $r$ counts refusals caused by the hidden part of $f$. So reductions with $O(\log m)$ calls are capped at $O(\log m/m)$, matching \paperref{18} up to a constant. A second table caps every reduction when the construction makes $o(m/\log(\ell m))$ forward queries per seed. Likelihood tables and challenge-list tables cover further cases, including every transformation that publishes its oracle answers. The case of many forward queries, many calls and hidden replies remains open (Section~\ref{sec:open}). On the non-black-box side, exponential one-sided pseudorandomness gives constant density, and a one-sided generator concentrated at a computable scale gives constant-error hardness of $\High^t$ against $\npp$.

\section{Combinatorial and information-theoretic counterparts}
\label{sec:combinatorics}

\topic{Binary linear hashing (\paperref{20}).}
The constants $1/\ee$ and $2/(t+2)$ come from counting problems that are interesting in their own right. For a random binary linear hash of a set $A\subseteq\F_2^n$ into buckets, \paperref{20} shows that at every load the expected number of occupied buckets is at most its fully independent value. More generally the probability generating function of the occupancy of a uniform bucket is compared with its binomial counterpart, and minimal affine dependencies control the gap. At every fixed positive load the expected empty fraction determines whether the empirical histogram of one random hash converges to Poisson. Its excess over the binomial prediction is comparable, up to a finite-size correction, to the additive energy of $A$ and to the expected squared total variation distance. Singletons give the same certificate at every fixed load up to $31/10$, and up to four for unions of independent affine flats, where the deficit can be as small as $\rho^{3/2}$. At every load above four their expectation can approach the Poisson value while every hash has a histogram bounded away from Poisson. For witness isolation, the independent value is an exact upper bound up to unit load and affine subspaces are the minimizers at unit load. For simple tabulation with a fixed number of characters, occupancy differs from fully random hashing by $O(1)$ at every load, and the sharp worst-case relative error in minwise hashing is of order $1/n$ for two characters and $1/\sqrt n$ for three or more \cite{pt}. Finally, optimizing over all masks of a pool of $M$ candidates, the game in which a random mask must meet every nonempty witness set in a count not divisible by three has value $\theta_3+c_3/M+O(M^{-2})$, with an explicit positive algebraic constant $c_3\approx0.0272$.

\topic{Broadcast proofs and index coding (\paperref{9} and \paperref{12}).}
When one proof is broadcast to receivers who each hold side information, simultaneous success is bounded by the zero-error broadcast rate of the side-information pattern. \paperref{12} proves this local-test bound combinatorially and turns it into a mutual-information inequality that Shannon inequalities alone do not imply, as the Sun--Jafar instance \cite{sj} shows. As an application it determines the exact exponent of joint decoding success below the optimum in lossy index coding, for groupcast patterns, finite alphabets and quadratic Gaussian sources. At the first-order threshold the formula recovers the optimal rate. For unicast patterns with finite alphabets this rate also follows from the separation theorem of Tian, Chen, Diggavi and Shamai \cite{tcds}.

\section{A map of implications and barriers}
\label{sec:map}

Figure~\ref{fig:map} shows the four hypotheses and how they are related. Table~\ref{tab:rows} lists the choice problems that characterize or follow from each, and Table~\ref{tab:oracles} lists the oracle constructions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  hyp/.style={draw=ink,thick,rounded corners=3pt,fill=ink!5,minimum width=3.6cm,minimum height=.95cm,align=center,font=\small},
  imp/.style={-{Latex[length=2.4mm]},thick,ink},
  bar/.style={-{Latex[length=2.4mm]},thick,warn,dashed},
  lab/.style={font=\scriptsize,align=center,fill=white,inner sep=1.5pt}]
\node[hyp] (gen) at (0,0) {$\Gen$\\[-1pt]{\scriptsize one-sided generators}};
\node[hyp] (owf) at (7.4,0) {$\OWF$\\[-1pt]{\scriptsize one-way functions}};
\node[hyp] (conp) at (0,-3.6) {$\coNP\not\subseteq\npp$};
\node[hyp] (np) at (7.4,-3.6) {$\NP\not\subseteq\pp$};
\draw[imp] ([yshift=2mm]gen.east) -- node[lab,above=1pt]{PRG against circuits} ([yshift=2mm]owf.west);
\draw[bar] ([yshift=-2mm]owf.west) -- node[lab,below=1pt]{Paper 6} ([yshift=-2mm]gen.east);
\draw[imp] ([xshift=-7mm]gen.south) -- node[lab,left=1pt]{complement\\ of the range} ([xshift=-7mm]conp.north);
\draw[bar] ([xshift=7mm]conp.north) -- node[lab,right=1pt,pos=.35]{Paper 15} ([xshift=7mm]gen.south);
\draw[imp] (conp) -- node[lab,below=1pt]{trivial} (np);
\draw[bar] (conp.north east) -- node[lab,pos=.55]{Paper 5} (owf.south west);
\end{tikzpicture}
\caption{The four hypotheses of the series. Solid arrows are implications. Dashed arrows have no relativizing proof: the paper named on the arrow constructs an oracle in which the source holds and the target fails. Paper 15 also gives an unconditional equivalence between $\Gen$ and worst-case hardness of the $K^t$ threshold problem at logarithmic computational depth.}
\label{fig:map}
\end{figure}

\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{2.5cm}X>{\raggedright\arraybackslash}p{1.6cm}@{}}
\toprule
Hypothesis & Choice problem that it governs & Papers\\
\midrule
$\NP\not\subseteq\pp$ & Separate verification blocks of size $O(\log n)$: exact threshold $\prod_B 2/(|B|+2)$, so $(2/3)^k$ for $k$ pairs. Constant-probability witness isolation is impossible. & 3, \cite{bdconst}\\[2pt]
$\coNP\not\subseteq\npp$ & No refinement to $2^{m^{1-\epsilon}}$ outputs. Coupling one-or-two outputs above $2/3$ is impossible, and the stochastically ordered value is the exact limit. Joint verification of $k$ pairs: exact threshold $2/(k+2)$. Hybrid Block Law. & 1, 2, 3\\[2pt]
$\OWF$ & Randomized choice of a slot at $2/3$ on one fixed experiment. Planted batch filters at $2/(b+2)$, with sharp concentration. Sampled games above the realizably monotone value. Mild hardness of $\High^t$ for randomized algorithms. Printing a solution of a total search problem. & 4, 5, 7, 8, 9\\[2pt]
$\Gen$ & Nondeterministic selection at $2/3$ on the same experiment. Persistent loss of one-sided advantage, single-preimage selection, range nonmembership. Mild hardness of $\High^t$ for $\npp$. Agreeing on indices. Binomial benchmarks for lossy compression. Failure of certified counting is equivalent to $\neg\Gen$. Logarithmic-depth $K^t$ threshold problem. & 5, 7, 8, 9, 15, 22\\
\bottomrule
\end{tabularx}
\caption{Each hypothesis and the choice problems it governs. In the first two rows the entries are sharp thresholds under the hypothesis. In the last two rows most entries are equivalences; the compression bounds of Paper 22 are one-directional.}
\label{tab:rows}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{1.1cm}X@{}}
\toprule
Paper & What the oracle shows\\
\midrule
1 & Refinement to $m/2^{\sqrt{\log m}}$ outputs with $\PH\ne\Sigma_2^p$; refinement to $2^{\lfloor m/2^{\sqrt{\log m}}\rfloor}$ outputs with infinite $\PH$; second-level conjecture for fixed multiplicities is not relativizing.\\
2 & All rational stochastically ordered systems realized at once with $\coNP$ exponentially hard for nondeterministic circuits.\\
3 & Large verification blocks with extra $\NP$ proofs separate from the joint bound.\\
5 & Hard choices and exponentially hard $\coNP$ without (even infinitely often) one-way functions.\\
6 & One-way permutation, pseudorandom generator and exponentially hard demi-bit, but no super-bit.\\
7$^\ast$ & Theorem~B: constant error needs $\Omega(\log N)$ advice in general. Lattice oracle: single-call maps have error $O(\Delta/k)$ under stretched-exponential security.\\
10 & Witness threshold at any prescribed budget; $\PH=\UP\cap\coUP$ with nonuniform generators defeated.\\
11, 13$^\ast$, 14$^\ast$ & One-way function whose transformations are easy on singletons when they disclose answers, follow few chains, or reveal sketches.\\
15 & $\coNP$, the $K^t$ gap problem and a one-way permutation exponentially hard, yet $\Gen$ fails.\\
16$^\ast$, 18$^\ast$, 21 & Systematic linear maps below the rank and width thresholds are invertible on singletons.\\
17 & $\Avoid\in\FSP\setminus\FP^{\NP}$, even with $S^{1/8}$ advice bits.\\
19$^\ast$ & Black-box tables that cap hard-singleton density.\\
\bottomrule
\end{tabularx}
\caption{Oracle constructions in the series. An asterisk marks constructions with long combinatorial arguments that most need an independent check before publication.}
\label{tab:oracles}
\end{table}

\topic{Techniques that recur.}
Four techniques carry most of the series.
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{One-sided comparison by minimax.} If no small $\NP$ test prefers one class of instances, a hybrid that replaces one planted alternative by two at a time charges each step a fixed fraction. This produces the thresholds $2/(t+2)$, the Block Laws and the binomial benchmarks of \paperref{22}.
\item \emph{Hashing preimage counts.} Hashing the preimages of a point and asking whether any hits zero gives a positive certificate. Summing over hash lengths estimates log preimage counts, which drives the entropy argument of \paperref{7} and the surprisal estimates of \paperref{8}.
\item \emph{Hidden keys.} Most oracles hide one key per row and prove that small $\NP$ circuits cannot certify a blank row. Random-subset isolation \cite{p15}, colored potentials \cite{p7}, menus \cite{p14} and chain charging \cite{p13} handle increasingly adaptive adversaries.
\item \emph{Poisson limits.} Fiber sizes of random permutations, of linear hashes and of systematic maps tend to Poisson laws. The singleton fraction $1/\ee$ is the common constant (\paperref{16}, \paperref{20}, \paperref{21}).
\end{enumerate}

\section{Open problems}
\label{sec:open}

We list the problems that would most change the picture, in order of importance.

\begin{problem}[One-way functions and one-sided generation]
Do one-way functions imply $\Gen$? Equivalently, on the fixed two-slot experiment of \paperref{7}, does randomized hardness at $2/3$ force persistent inverse-polynomial failure of nondeterministic selection? By \paperref{6} the proof cannot relativize. If the implication fails, range membership on the mixture of uniform strings and images of $J$ would have exact $\NP$ certificates and nonmembership would have $\npp$ certificates of error $n^{-c}$ infinitely often, while uniform randomized tests are blind.
\end{problem}

\begin{problem}[Worst case to one-sided average case]
Does $\coNP\not\subseteq\npp$ imply $\Gen$? By \paperref{15} no relativizing proof exists. Since $\Gen$ is equivalent to worst-case hardness of the $K^t$ threshold problem at logarithmic computational depth, while the hard instances of low $K^t$ in the oracle fall outside the depth promise by a linear margin, a proof would have to transfer hardness from such instances to instances of logarithmic depth. A positive answer would base every $\Gen$-conditional statement of the series on a classical hypothesis.
\end{problem}

\begin{problem}[The isolation threshold]
Can a black-box construction extract constant hard-singleton density from every one-way function? \paperref{18} gives $\Omega(s/m)$ at security $2^{-s}$, and \paperref{19} rules out constant density for many classes of reductions. The remaining case has a transformation that hides some forward replies, a reduction whose queries hide the challenge, and many calls and forward queries. The first test case is a systematic map $X+Tf^q(X)$ with at least $m/\log m$ unrestricted rows.
\end{problem}

\begin{problem}[Constant error for range nonmembership]
Does $\Gen$ give a map with constant uniform error for range nonmembership, without advice? By Theorem~B of \paperref{7} no relativizing proof works for maps with $o(\log N)$ advice bits, while in the same oracle $O(\log N)$ advice bits suffice. The universal complete map of \paperref{7} reduces the question to one map.
\end{problem}

\begin{problem}[Exact values of worst-case choice]
Determine the universal value for single-valued refinement of two or three outputs, now known to lie in $[0.643,0.68]$ against the stochastic value $3/4$ (\paperref{2}). Settle the second-level conjecture of Hemaspaandra, Ogihara and Wechsung for fixed multiplicities, which by \paperref{1} needs a nonrelativizing argument.
\end{problem}

\begin{problem}[Pair versus crowd]
Is range avoidance in single-valued $\FP^{\NP}$? By Korten's theorem this would give near-maximum circuit lower bounds for $\Ecls^{\NP}$, and by \paperref{17} the answer is no relative to an extended Wilson oracle.
\end{problem}

\begin{problem}[Unconditional short proofs]
Prove an unconditional lower bound on the proof length needed to certify incompressibility, beyond the restricted verifier classes of \paperref{10}. Removing the multiplicity condition in its communication bound would already give a new Arthur--Merlin communication lower bound.
\end{problem}

\begin{problem}[Extremal linear hashing]
Determine the maximum isolation probability $\sigma(A)$ of a set $A$ of size $2^d$ in $\F_2^{d+1}$ under random linear hashing, and all maximizers. \paperref{20} settles $d=3$ by enumeration: the maximizers are exactly the sets of least additive energy. At $d=4$ the isolation probability is no longer a function of the energy.
\end{problem}

\section{Reading guide}
\label{sec:guide}

A reader who wants the main ideas quickly can read \paperref{7} first, for the two rows and the sharp threshold, then \paperref{2} for the two values, \paperref{8} for singleton certificates, and \paperref{19} for the isolation threshold. \paperref{15} explains why the hypothesis $\Gen$ is the right one and what it would take to remove it. \paperref{20} and \paperref{12} can be read independently of the rest. Table~\ref{tab:papers} lists all papers.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}r X r >{\raggedright\arraybackslash}p{3.1cm}@{}}
\toprule
No. & Title & Pages & Theme\\
\midrule
1 & How many outputs can an NP function discard? & 18 & Worst-case choice\\
2 & When can NP decisions be coupled? & 22 & Worst-case choice\\
3 & Which witnesses can be checked together? Verification blocks and hybrid block laws & 14 & Worst-case choice\\
4 & Planted witness selection, block laws, and one-way functions & 15 & Samplable choice\\
5 & Choice with sampled inputs and hard choices without one-way functions & 17 & Samplable choice\\
6 & Demi-bits without super-bits & 14 & Samplable choice\\
7 & One-sided computational comparison and witness isolation & 49 & Samplable choice (hub)\\
8 & Singleton certificates and incompressibility & 24 & Certificates\\
9 & The cost of agreeing on witnesses & 25 & Certificates\\
10 & Short proofs of incompressibility & 26 & Certificates\\
11 & Hardness on singleton fibers & 14 & Certificates\\
12 & Exact strong converses for lossy index coding & 16 & Information theory\\
13 & Hidden oracle chains and singleton inversion & 18 & Isolation\\
14 & Oracle inversion for public sketches and private inputs & 28 & Isolation\\
15 & Does $\coNP\not\subseteq\npp$ imply one-sided pseudorandomness? & 10 & Certificates\\
16 & One-way permutations in systematic linear maps & 35 & Isolation\\
17 & Choice from a pair versus choice from a crowd & 20 & Worst-case choice\\
18 & Witness isolation by systematic linear maps & 30 & Isolation\\
19 & The isolation threshold for one-wayness & 68 & Isolation\\
20 & The exact extremes of binary linear hashing & 49 & Combinatorics\\
21 & The ordered width threshold for one-way permutations & 11 & Isolation\\
22 & Lossy compression and certified counting under one-sided pseudorandomness & 12 & Samplable choice\\
\bottomrule
\end{tabularx}
\caption{The papers of the series. Page counts refer to the versions of December 2026. Papers 7, 12 and 20 are posted on Hexagon \cite{p7,p12,p20}.}
\label{tab:papers}
\end{table}

\topic{Acknowledgement.}
Claude (Anthropic) was used to draft this overview from the papers of the series and to check its statements against them. The author is responsible for the content.

\end{document}